\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Pointwise Equidistribution on Single Diagonal Rays and Dependent Stationary Matrix Products},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\HH}{\mathrm H}
\newcommand{\II}{\mathrm I}
\newcommand{\cR}{\mathcal R}

\newcommand{\law}{\operatorname{Law}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\sm}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}

\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Ha}{m_X}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\cK}{\mathcal K}

\title[Pointwise Equidistribution from Stationary Sources]{Pointwise Equidistribution on Single Diagonal Rays and Dependent Stationary Matrix Products}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
For any hyperbolic toral automorphism $\gamma\in\SL_2(\Z)$ and any ergodic $\gamma$-invariant probability $\lambda$ on $\R^2/\Z^2$ of positive entropy (with no lower bound on the entropy), we prove almost-sure pointwise Haar equidistribution on $\SL_3(\R)/\SL_3(\Z)$ along single diagonal rays $D_s L_{v\gamma^j}$, uniformly over integers $|j|\le CR$ and along any fixed positive step, without transverse averaging. Integrating over $v$ resolves Remark~1.5 of Shi (\arx{1103.1244}, version~5) with full mass retention and supplies the no-escape input for the Einsiedler--Fishman--Shapira all-shifts Littlewood conclusions. We also prove almost-sure pointwise equidistribution on $\SL_d(\R)/\SL_d(\Z)$ for products of expanding block similarities driven by arbitrary two-sided stationary ergodic finite-alphabet processes (allowing overlaps and non-mixing sources) satisfying a conditional affine-span hypothesis, addressing the dependent-increment question of Prohaska and Sert (\arx{1907.08090}, Section~1.2.1). The proof combines a Chabauty-compactification non-escape lemma with a conditional resampling argument whose quadratic derivative recovers all expanding directions from one contracting displacement.
\end{abstract}

\maketitle

\section{The single ray}\label{torstatement}
Write $X_d=\SL_d(\R)/\SL_d(\Z)$, with left action on column
lattices and Haar probability $\Ha$. For $d=3$ put
\[
  D_s=\diag(e^{-s/2},e^{-s/2},e^s),\qquad
  L_v=\sm{I_2}{0}{-v}{1}\Z^3,\quad v\in\R^2/\Z^2
\]
using rows $v$. Let $\gamma\in\SL_2(\Z)$ be hyperbolic and
$\lambda$ an ergodic invariant probability of $v\mapsto v\gamma$
with positive entropy.
\begin{theorem}\label{tor}
For $\lambda$-almost every $v$, for each fixed $C<\infty$, $C\ge0$,
\[
 \frac{1}{R}\int_0^R\delta_{D_s L_{v\gamma^j}}\,ds
 \ \longrightarrow\ \Ha
 \qquad(R\to\infty),\quad\text{uniformly for integers }|j|\le CR .
\]
This holds also for sampling at any fixed positive step.
\end{theorem}

In particular one can take $j=0$ throughout. All convergence of
probabilities is weak. In Shi's convention invert the lattice
representative and act on the right, with time $s/2$. Integrating
the fixed-ray conclusion over $v$ gives full retention of mass
and Haar convergence in the setting of \cite[Theorem 1.3 and
Remark 1.5]{Shi}. There is no lower bound on the positive entropy
in Theorem~\ref{tor}. A fixed point at zero illustrates the failure
at entropy zero. This argument does not use a previous no-escape
or rectangular convergence assertion.
\section{Products with stationary increments}\label{products}
Let $n,m\ge1$, $d=n+m$, $q=mn$, $E=\Mat_{m\times n}(\R)$.
Write
\[
 a_s=\diag(e^{-ms/d}I_n,e^{ns/d}I_m),\qquad
 u(x)=\sm{I_n}{0}{x}{I_m},\quad x\in E .
\]
Thus $a_s u(x)a_{-s}=u(e^s x)$ and $D_s=a_{3s/2}$ when
$(n,m)=(2,1)$. Let $\cK$ be the compact group of block orthogonal
matrices of determinant one preserving the two blocks. Write
$k\cdot x$ for the orthogonal action induced by conjugation on $u$.

On a finite alphabet choose $s_i>0$, $k_i\in\cK$, $c_i\in E$.
For the letter $i$ define
\[
 A_i=a_{s_i}k_i,\quad g_i=A_i u(c_i),\qquad
 \phi_i(x)=c_i+e^{-s_i}k_i^{-1}\cdot x .
\]
Let $(\Omega,\PP,T)$ be a two-sided stationary ergodic symbolic
process with left shift. Put $p=(\omega_j)_{j\le0}$, $i=\omega_1$,
\[
 x(\omega)=\lim_{N\to\infty}\phi_{\omega_1}\cdots\phi_{\omega_N}(0),
 \qquad x(\omega)=\phi_i(x(T\omega)).
\]
Composition is from right to left. We assume that almost surely
\begin{equation}\label{span}
  \operatorname{aff}\supp\law(x\mid p)=E .
\end{equation}
This hypothesis concerns the future after observing the past.
An unconditional span alone is insufficient for the proof.

\begin{theorem}\label{walk}
Assume \eqref{span}. For each fixed $z_0\in X_d$, almost surely,
\[
 \frac1N\sum_{j=0}^{N-1}\delta_{g_{\omega_j}\cdots g_{\omega_1}z_0}
       \longrightarrow\Ha,\qquad
 \frac1R\int_0^R \delta_{a_s u(x(\omega))z_0}\,ds
       \longrightarrow\Ha ,
\]
where the length-zero product is the identity. More precisely, the
joint empirical law of the shifted process $T^j\omega$ and the
length-$j$ product applied to $z_0$ tends to $\PP\otimes\Ha$.
\end{theorem}

There is no separation assumption on the similarities or mixing
assumption on the process. The null set can depend on $z_0$.
If every finite word has positive conditional probability given
almost every past, \eqref{span} holds whenever the attractor spans
$E$ affinely. This includes full-shift Gibbs probabilities for
H\"older potentials. Indeed the uniform Gibbs bounds and bounded
variation of the sums on each cylinder give
$\PP([uv])\ge c\PP([u])\PP([v])$ for consecutive words, with
$c>0$ independent of their lengths. Pass to the full past by
martingale convergence.

Simmons and Weiss \cite{SW} treat random walks and approximation
on fractals with independent symbols. Prohaska and Sert
\cite[Section 1.2.1]{PS} ask about dependent increments beyond
Markov chains. Theorem~\ref{walk} concerns the indicated block
family under \eqref{span}. It gives no general classification of
stationary random walks on Lie groups.
\paragraph{An ergodic example without mixing.}
Take $r=q+1$ letters, identity rotations, and translations zero
and the $q$ matrix units. The fixed points span $E$ affinely.
For a uniform circle phase $\theta$ and irrational $\alpha$, draw
the letters independently given $\theta$. At time $j$ give two
letters probabilities $1/r\pm\cos(2\pi(\theta+j\alpha))/(2r)$
and the others probability $1/r$. This is an ergodic factor of
the product of the rotation and a Bernoulli shift. Every length-$l$
word has conditional probability at least $(2r)^{-l}$. Yet the
covariance of the first-letter indicators at lag $j\ne0$ equals
$\cos(2\pi j\alpha)/(8r^2)$ and does not tend to zero.

\paragraph{Plan.}
Sections~\ref{coupling}--\ref{escape} treat a common joining and
its boundary. Sections~\ref{returns}--\ref{localend} prove rigidity
in the interior. Sections~\ref{apps}--\ref{endsec} construct the
joinings in the two applications. The two opposite ends of one
toral orbit require separate conditioning arguments. We never
assume those ends are independent.

\section{The conditional rigidity statement}\label{coupling}
Use a finite-alphabet two-sided source law $\PP$, initially ergodic.
We allow a more general bounded measurable $x(\omega)\in E$.
Write $S_N=\sum_{j=1}^N s_{\omega_j}$, $\bar s=\EE s_i$, $h=h_\PP(T)$.
We require the following two properties.
\begin{enumerate}
\item Given $\omega_0,\ldots,\omega_N$, the possible $x$ have
diameter at most $C e^{-S_N}$ on a fixed conull set.
\item Almost surely the law of $x$ given $p$ gives zero mass to
every zero set of a nonzero real polynomial on $E$.
\end{enumerate}
Use $\bar X$ for the closure of $X_d$ among closed subgroups of
$\R^d$, described below. Write
\[
  S(\omega,g)=(T\omega,A_i g),\qquad z=u(-x(\omega))g .
\]
Consider an $S$-invariant probability $P$ projecting to $\PP$
and satisfying the conditional law identity
\begin{equation}\label{inn}
  \law_P(\omega\mid p,z)=\law_{\PP}(\omega\mid p).
\end{equation}
The same notation for conditional kernels always means equality
almost surely. All spaces used for conditioning are standard Borel.

\begin{proposition}\label{interior}
If $P$ gives full mass to $\Omega\times X_d$, then
$P=\PP\otimes\Ha$.
\end{proposition}
We first explain the passage to ergodic components, also for
a nonergodic source. Given $p,z$, independently draw two futures,
keeping the common past, and form $g=u(x)z$ and $g'=u(x')z$.
Under negative iteration the source sequences approach one another
and the shear between the two lattice coordinates shrinks at least
as fast as $O(e^{-j s_-})$, $s_-=\min_i s_i>0$. This also gives
convergence of their distance on the compactification by continuity
of the action. Both samples have law $P$.

Backward Birkhoff averages of a countable dense family of continuous
tests give identical ergodic component labels for the two samples.
Thus the label is measurable modulo null sets with respect to
$(p,z)$, by conditional independence. Disintegrating \eqref{inn}
over the label preserves the identity in each typical component.
Here the kernel on the right is still the conditional given the
past in that component's source projection, by conditioning again.
The two source hypotheses pass as well. This justifies reduction to
ergodic $P$ in Proposition~\ref{interior}, and allows a nonergodic
source whenever the two hypotheses hold for the initial source law.

\section{No loss of mass}\label{escape}
Equip closed subgroups with the Chabauty topology, equivalently
Hausdorff convergence of their unions with infinity in the one-point
compactification of $\R^d$. Limits are closed subgroups by passing
to limits of differences. The space is compact metrizable, and the
linear action is jointly continuous. The usual lattice space embeds
with its original topology. In fact, a sequence leaving compact sets
has a subsequence of shortest vectors tending to zero by Mahler's
criterion. Their integer multiples give a full line in each limiting
subgroup after passing to convergent directions. This precludes
a lattice limit, and convergence in an ordinary lattice chart gives
closed-set convergence directly.

A boundary subgroup $H$ has nonzero identity component $W$ and
proper linear span. For the latter, otherwise extend a nonzero
vector in $W$ to a basis from $H$ and scale that vector in its line
to give determinant of absolute value strictly between zero and one.
Approximate the basis by lattice vectors, contradicting integrality.
Here we use the elementary description of closed additive subgroups
as a vector space plus a discrete subgroup of its orthogonal
complement. Indeed remove a maximal vector space, and any sequence
of remaining nonzero elements tending to zero would give another
line. The map $H\mapsto W$ is Borel. The incidence condition
$v\in W$ is closed by testing rational multiples of $v$, and
compactness of each Grassmannian gives measurability of dimension
and continuity on each dimension stratum.

Fix a continuous nonnegative compactly supported radial bump $\phi$
equal to one near zero. Give $H$ Haar measure $\eta_H$ normalized
by $\eta_H(\phi)=1$. This varies vaguely continuously. On a given
compact set a finite cover by sufficiently small balls uniformly
bounds mass, since each occupied ball can be translated by a
subgroup element into the plateau. Any vague subsequential limit
is normalized, supported on the limit subgroup and translation
invariant there by approximation of each subgroup element. Use
uniqueness. Thus
\[
 \delta_i(H)=\log\eta_H(\phi\circ A_i)
\]
is bounded continuous. On lattices it equals the increment under
$A_i$ of $\mathcal H(L)=\log\sum_{\ell\in L}\phi(\ell)\ge0$.

\begin{lemma}\label{boundary}
If an invariant law as in \eqref{inn} satisfies $\int\delta_i(g)\,dP
\ge0$, it gives the boundary zero mass.
\end{lemma}
\begin{proof}
The interior and boundary restrictions separately retain \eqref{inn}
since membership is decided by $z$. The mean increment on the
interior vanishes by truncating the finite height and using bounded
convergence on the differences. Suppose the normalized boundary
restriction exists. Its $W$ almost surely splits into top and bottom
parts. Indeed, for any subspace, along successive products of the
$A_i$ the distance to the set of split subspaces tends to zero.
Use a basis adapted to the projection onto the bottom block.
The top components of the remaining basis vectors shrink relative
to the bottom, and block rotations preserve the distance to the
split set. Stationarity gives the assertion.

Condition on $p,z$. If the identity component of $z$ contains
$(v,w)$ with $v\ne0$, its intersection with the bottom must be
the entire bottom. Otherwise splitting after applying $u(x)$
would require $w+xv$ to lie in that proper intersection, imposing
a forbidden affine equation. Thus either $W$ is a nonzero subspace
of the bottom or it contains the whole bottom. In both cases the
Euclidean Jacobian $J_i(W)$ of $A_i:W\to A_iW$ exceeds one
uniformly, since $W$ is proper.

More explicitly $\log J_i(W)$ is $ns_i\dim W/d$ in the first
case and $ms_i(n-\dim W_{\rm top})/d$ in the second.
Let $M(H)$ be the integral of $\phi$ against Euclidean volume on
each coset of $W$, summed over the discrete quotient. It is finite,
positive and measurable. For small enough $r$ the integral of
$\phi(\cdot/r)$ against $\eta_H$ is $r^{\dim W}$ times the integral
of the restricted radial bump on $W$, divided by $M(H)$.
This also verifies measurability. Change variables on each coset:
\[
 \delta_i(H)=\log M(A_iH)-\log M(H)-\log J_i(W).
\]
The coboundary is bounded, so its mean vanishes by truncation.
The boundary thus has strictly negative mean increment, which
proves the lemma.
\end{proof}
This step allows a nontrivial discrete quotient even on the
boundary. For example in two blocks of size two the direct sum of
one bottom line and a unimodular lattice in a complementary
top-bottom coordinate plane is a boundary subgroup. Lower shears
fix the pure bottom line. There is no reason to infer that a
nonzero bottom component must always exhaust that block.

\section{Coding visits in the interior}\label{returns}
Assume henceforth that $P$ is ergodic and supported in the interior,
with lattice marginal $\nu$. Use a quotient metric from a
right-invariant Riemannian metric on $\SL_d(\R)$, so a small
left displacement is uniformly small on $X_d$. We write $g$ also
for a local lift. Choose a small precompact chart $K$ with positive
$\nu$-mass, and denote the lifted rows by
\[
             G=\binom{P_0}{L},\qquad
             P_0\in\Mat_{n\times d},\quad L\in\Mat_{m\times d}.
\]
The symbols $P_0,L$ refer to rows only in formulas for a lift.
The lattice marginal is nonatomic by \eqref{inn}, since each
shear stabilizer is discrete and conditional samples are diffuse.

At a visit record the gap $l$ from the preceding visit and
$\gamma_0\in\SL_d(\Z)$ satisfying
\[
  G_{\rm now}=A_{\rm word}\,G_{\rm previous}\,\gamma_0,
\]
where the intervening product is in chronological order with
latest step on the left. The gap has finite conditional mean by
Kac's lemma. Its entropy is finite by comparison with a geometric
distribution, and there are at most $\exp(O_K(1+l))$ matrices
for a fixed gap by the norm bounds. Record a dummy symbol outside
$K$. Also record a countable subpartition of $K$ with finite
entropy and some positive-mass cells of arbitrarily small lift
diameter. Such cells can be chosen disjoint with masses at most
$2^{-j}$ for the $j$th, by nonatomicity, and the rest kept as one
cell. Call the resulting partition $\cR$. Write $J$ for the
joint symbol of $\omega_0$ and $\cR$. Put
\[
   \mathcal B=\sigma(J_i:i\le0),\qquad \mathcal D=\sigma(J_i:i\ge0),
   \qquad J_i=J\circ S^i .
\]
In subscripts denoting time, $i$ is an integer rather than the
letter $\omega_1$.

Two initial lifts in $K$ with the same future symbols differ by
left multiplication by $M$, whose value at a common future visit
is $A_{\rm word} M A_{\rm word}^{-1}$, since right transitions
cancel. The lower off-diagonal block vanishes by boundedness as
elapsed time grows. The two diagonal blocks must equal identity,
since the distances of these blocks from identity in Frobenius
norm are preserved and there are common visits in arbitrarily
small cells. Thus $M$ is an upper shear. Common past analogously
gives a lower shear. These assertions are on a common invariant
conull set, by recurrence and ergodicity. In particular $J$
generates. At any initial visit a two-sided name determines the
lattice and the source. Recurrence supplies a visit for other
initial points.

For later use the same future calculation for a shared name through
time $N$ bounds the lower block of $M$ by $C_K e^{-S_j}$ if the
last visit is $j\le N$. This bounds the distance of the two bottom
row spaces by $O_K(e^{-S_j})$, using the small lift chart.

\section{Diffuse contracting displacements}\label{atom}
We next prove that, conditional on $\mathcal D$, the lattice
coordinate is almost surely nonatomic. This is necessary because
the source can carry positive entropy even if little extra entropy
has yet been proved for the joint law.

Set $s_-=\min_i s_i$, $s_+=\max_i s_i$. With normalized Haar
measure $dk$ on $\cK$, define
\[
 \mu=\bar s^{-1}\int\int_0^{s_i}\int_{\cK}\delta_{a_u k g}\,dk\,du\,dP .
\]
This is $a_t$-invariant by cancellation at the two roof endpoints.
Indeed the translated upper endpoint has the same averaged law
as the translated lower one, by stationarity and right invariance
of $dk$. Use independent uniform $u\in[0,s_-]$ and Haar $k$ for
the shorter interval, and call the law of $a_u k g$ there $\rho$.
Then $\rho\le(\bar s/s_-)\mu$.

\paragraph{Positive entropy in the shorter interval.}
Fix $0<\delta<s_-$, $B=a_\delta$. Resample as after
\eqref{inn}, using the same $u,k$ on the two samples. Their
points are distinct almost surely by discreteness of stabilizers.
Their backward $B$-orbits have distance $O(e^{-j\delta})$ at
time $-j$. Hence the two points lie in the same $B$-ergodic
component of $\mu$ almost surely, by backward Birkhoff averages
of countably many determining tests. Conditional on the common
label both marginals are absolutely continuous with respect to the
corresponding component, for almost every label under $\rho$.

A zero-entropy component is impossible for these labels. Choose
a countable separating family of balls whose binary names for
the paired points eventually agree in negative time. This is
possible for dense choices of radii at each of countably many
dense centers, since the total lengths of the separating intervals
of radii are summable for each pair. Use Fubini. For each binary
partition zero entropy makes the present a function of the strict
past almost surely at every integer time. This applies to both
marginals. Agreement sufficiently far back propagates to time zero,
contradicting distinctness.

\paragraph{Why a hidden rotation cannot encode the past.}
Suppose the conditional lattice law given $\mathcal D$ had an
atom with positive probability. There would be an event $F$ of
positive probability on which $g$ equals a measurable function of
the future name. For example, embed the state space into $[0,1]$
by a Borel injection and use one of the countably many rational
conditional quantiles hitting an atom. Continue to draw $u,k$
independently on the shorter interval. On $F$ the law of
$y=a_u k g$ is bounded by a constant times $\mu$ and is
absolutely continuous relative to $\rho$.

There is a finite partition $\mathcal Q$ of $\bar X$ with
$\mu$-null boundaries for which
\begin{equation}\label{positive}
  \liminf_{N\to\infty} N^{-1}\HH_F(W_N)>0,\qquad
  W_N=(\mathcal Q(B^{-j}y))_{0\le j<N}.
\end{equation}
Indeed use an increasing generating family of such partitions.
By the preceding paragraph some member has positive entropy
on a set of components of positive conditional mass. Apply the
nonergodic Shannon--McMillan--Breiman theorem for $\mu$ to that
member. The information under the restricted law is bounded
below by the original information minus a fixed constant by
domination. Fatou's lemma proves \eqref{positive}. Subscripts on
entropy or probability indicate restriction to an event followed
by normalization.

Enlarge $J$ by any fixed finite quantization of $g$, calling the
result $J'$. Put $\mathcal D'=\sigma(J'_i:i\ge0)$. For $M=O(N)$
the reverse entropy rate formula gives
\[
 \II((J'_{-M},\ldots,J'_{-1});\mathcal D')
 =\HH(J'_{-M},\ldots,J'_{-1})-M h(S,J')=o(N).
\]
This still holds on $F$, since the original information plus
$\log 2$ bounds $P(F)$ times the conditional mutual information
there, by the chain rule with the event indicator. Under that
restriction $W_N$ is determined by $\mathcal D',u,k$.

On the other hand, one can predict $W_N$ to arbitrarily small
mean symbol error using only $J'_{-M},\ldots,J'_{-1}$, the one additional symbol $\omega_0$,
and a fixed
finite quantization of $u,k$. In fact, for
$S^-_l=\sum_{i=-l+1}^0s_{\omega_i}$ choose $l\ge1$ minimal with
$S^-_l\ge j\delta-\hat u$ for the quantized $\hat u$. Then
\[
 B^{-j}y=a_{u+S^-_l-j\delta}\, k
       k_{\omega_0}\cdots k_{\omega_{-l+1}}g_{-l},
\]
with a bounded remaining time and $l\le M-1$ for suitable $M=O(N+1)$.
Here $g_t$ with a time subscript denotes the lattice state at time
$t$. Quantize on the compactification. Uniform continuity of the
compact family of actions and isometry of right multiplication on
$\cK$ give arbitrarily small spatial errors. Domination by the
invariant $\mu$ bounds the probability of being near a partition
boundary uniformly in $j$, making the error probability at most
any prescribed small $\epsilon>0$.

By independence of the fresh phase, the mutual information between
the prediction and $W_N$ on $F$ is $o(N)+O_\epsilon(1)$.
Indeed $W_N$ is a function of $\mathcal D',u,k$ on $F$.
Adding $\omega_0$ to the predictor costs at most the logarithm
of the alphabet size and adding the quantized phase costs at most
its finite log cardinality, by the chain rule.
The residual entropy is at most
$N(H_2(\epsilon)+\epsilon\log|\mathcal Q|)$ by the finite alphabet
error bound, with $H_2$ binary entropy. Send $N$ to infinity and
then $\epsilon$ to zero to contradict \eqref{positive}. This proves
conditional nonatomicity for the original future name.

\section{Coordinates and a projected small-ball bound}\label{small}
Use a small chart $K$ in which the right $m$ columns of the
bottom block $L$ are invertible, making one fixed integral
change of basis if needed. Let $U\in E$ be the affine Grassmann
coordinate so that $L=L_2(U,I_m)$. Use $P_0$ and the rows of
$L$ modulo the row span of $P_0$ as complementary coordinates $V$.
More explicitly let $N(P_0)$ be a smooth $d\times m$ basis
matrix for $\ker P_0$ locally and use $P_0$ and
$L N(P_0)$, deleting one entry of the latter via determinant one.

Indeed choose a smooth right inverse $R(P_0)$ of $P_0$. Multiplying
the lift by $(R,N)$ on the right shows
$\det(LN)=\det(R,N)$, so an entry with nonzero cofactor can be
eliminated. The bottom block is recovered from $U,V$ by
$L_2=(LN)((U,I_m)N)^{-1}$. These coordinates are smooth on
a slightly enlarged chart. We take $K$ so small that all coordinate
bounds and invertibility estimates below hold on this enlargement.
In particular $P_0$ is an actual subvector of $V$ and lower
shears preserve $V$.

For a vector $w$ use the dyadic box index $[w]_i=\lfloor2^i w\rfloor$.
Let $E_0$ be any fixed positive-probability event requiring $g\in K$.
Use its probability law in the next lemma. Write $V_i=2^{-i}[V]_i$,
and let $P_i^0$ denote the top part of $V_i$. For a variation $b$
of $V$ write $b_P$ for the top part. Put
\[
  \sigma_i=\law(2^i(V-V_i)\mid[V]_i),\qquad
  \pi_i b=b_P N(P_i^0).
\]
Ignore finitely many levels if necessary to define $N$.
\begin{lemma}\label{tangent}
With Euclidean norms or their matrix counterparts,
\[
 \lim_{\eta\downarrow0}\limsup_{i\to\infty}
 \EE_{E_0}\sup_w(\pi_i)_*\sigma_i(B(w,\eta))=0 .
\]
\end{lemma}
\begin{proof}
Select one ball in the projected coordinates per box. It suffices
to bound the unrestricted probability, at a visit, of landing in
the selected ball of one's box, divided by $P(E_0)$. Centers of
open balls can be restricted to a countable dense set. Put
$t=i\log2$ and look back to visits $-j$ with
$S_j^-\in[t-W,t]$ for fixed $W$. At such a visit condition on
its entire future name. This specifies both the elapsed time and
the visit at zero. By Section~\ref{returns} lifts there at $-j$
vary by upper shears, with parameter $b$ having an atomless
conditional law by Section~\ref{atom}.

Two such lifts have the same bottom block at zero and the
difference of the top blocks at zero is
\[
  e^{-S_j^-} Q_1(b-b')Q_2^{-1}L,
\]
with $Q_1,Q_2$ orthogonal, from the known rotation word.
The parameter differences are bounded in the original chart.
Thus the possible $V$ at zero have diameter $O(e^W2^{-i})$
and meet at most $C_W$ boxes. Within one box $L N(P_i^0)$ is
uniformly invertible. Hence the selected ball pulls back to
a set of parameter diameter $O(\eta)$. We may take the parameter
to be the upper right relative block from a measurably chosen
reference lift in the fiber, or simply use the coordinates
$P_0 L^t(LL^t)^{-1}$ at the original visit, which differ by $b-b'$.
The integral of the largest conditional ball mass of radius
$C\eta$ tends to zero by nonatomicity.

In summing over $j$, retain the elapsed-time indicator. After
shifting the starting visit to zero by stationarity there are
at most $1+W/s_-$ forward indices satisfying it on each trajectory.
This bounds the total by a constant depending on $W$ times the
last integral. To bound missing visits, let $j_*$ be largest with
$S^-_{j_*}\le t$. Its elapsed time lies in $[t-s_+,t]$. With
$W=(R+1)s_+$ and $t$ large, absence of visits in the window
implies none in the first $R$ steps from $-j_*$. Shifting to
zero again gives an upper bound of $1+s_+/s_-$ times the
probability of no visit during $R$ steps. This tends to zero by
ergodicity. First take the upper limit in $i$, then let $\eta$
decrease, then let $R$ grow.
\end{proof}

\section{Information at a return}\label{info}
Fix a small product event of positive probability
\[
    E_0=\{z\in Z_0,\ x\in J_0\}
\]
where $Z_0$ is a small lift neighborhood and $J_0$ a small ball.
Take them near a joint support point so that $u(x)z$ stays in
one chart $K$ as above. Choose the return code for this $K$.
We use compatible lifts by local injectivity.

Let $w$ denote the bottom row space coordinate of $z$, with the
same choice of right columns as for $g$. If necessary choose a
common integral basis so the two minors are simultaneously
invertible. Indeed the condition on $m$ vectors defining the last
columns is a nonempty Zariski open condition, so rational columns
suffice. Take a basis of the saturated integral lattice in their
span, extend to an integral basis and adjust its sign. The top
$P_0$ and all $V$ coordinates are the same for $z$ and $g$.
Writing $F(U,V,r)$ for the new row space coordinate after applying
$u(r)$, we have
\[
   U=F(w,V,x),\qquad w=F(U,V,-x).
\]
All maps used here are uniformly smooth on appropriate slightly
larger boxes. In particular $F(U,V,0)=U$ and $F$ for the small
differences of two points in $J_0$ has a smooth inverse in $U$.

Write $h_J=h_P(S,J)$ and $e=h_J-h$. We record a conditioning
fact. In an ergodic finite-entropy symbolic process, the information
of a length $N$ block divided by $N$ tends to the entropy rate in
$L^1$, both unconditionally and given the whole preceding past.
The conditional assertion follows from the chain rule and the
$L^1$ ergodic theorem. For the other, the expected difference of
the informations is $o(N)$ by the entropy rate formula, and the
wrong-sign part has expectation at most one by the bound on
the mean ratio of unconditional to conditional word probabilities.
Under restriction to $E_0$, the entropy of a word given any data
differs from the restricted mean of its original conditional
information by at most $\log(1/P(E_0))$ by the relative entropy
chain rule. Thus the same entropy rates hold after restriction.

Use $X_N=\omega_0^N$, including time zero, and
$l=l(N)=\lfloor N\bar s/\log 2\rfloor$. On the restricted law,
\[
 \HH(X_N)=Nh+o(N),\quad
 \HH(X_N\mid p,z)=Nh+o(N),\quad
 \HH(J_1^N\mid\mathcal B)=Nh_J+o(N).
\]
In the second formula use \eqref{inn} before restricting. We
write consecutive symbols by inclusive subscripts and superscripts.

The last visit $j\le N$ satisfies $j/N\to1$ almost surely by
positive visit frequency, and $S_j/N\to\bar s$. The last bound
of Section~\ref{returns} shows that the joint name $J_0^N$
leaves at most $C(1+2^l e^{-S_j})^q$ choices for $[U]_l$.
The mean logarithm is $o(N)$ by bounded convergence after division
by $N$. Thus
\begin{equation}\label{upper}
    \HH([U]_l,X_N)\le Nh_J+o(N).
\end{equation}
In this formula and below $J_0^N$ denotes a name, distinct from
the small ball used to define the event.

Conversely $\mathcal B$ determines $p,V$ at the visit. We claim
\begin{equation}\label{predict}
   \HH(J_1^N\mid\mathcal B,X_N,[w]_l)=o(N).
\end{equation}
Indeed common data specify $V$ and confine $w$ to diameter
$O(2^{-l})$, and $x$ to $O(e^{-S_N})$. Thus initial lifts differ
by a lower shear of size $O(2^{-l}+e^{-S_N})$. At time $j$ this
is multiplied in norm by $e^{S_j}$. For every fixed $\epsilon>0$
the bound tends uniformly to zero for $0\le j\le(1-\epsilon)N$
outside a set of probability tending to zero, by the ergodic
theorem. The source name is known through $N$.

To justify prediction for a countable measurable return partition,
first coarsen it to a finite partition with arbitrarily small
conditional entropy of the finer symbol. Restoring the refinement
costs at most this entropy divided by $P(E_0)$ per time by
stationarity and conditioning on the event indicator. Choose
disjoint compact cores in the finitely many joint atoms of
arbitrarily large total measure. For the indicated times the
possible states meet at most one core outside the exceptional
set, using the product metric on the source and lattice. Predict
that atom if present, or minimize conditional error. The mean
error is bounded by the exceptional probability plus the omitted
mass divided by $P(E_0)$. The finite alphabet entropy bound,
then letting $\epsilon$ decrease, proves \eqref{predict}.
Consequently
\begin{equation}\label{lower}
    \HH([w]_l\mid p,V)\ge Ne-o(N)
\end{equation}
by the chain rule and $\HH(X_N)=Nh+o(N)$.

\section{Several futures and a quadratic term}\label{several}
On the restricted law sample $q+1$ conditionally independent
futures given $p,z$, counting the original as number zero.
Write $x_j$ for their values, $x_0=x$, $r_j=x_j-x$ and
$U_j=F(U,V,r_j)$. Use $C_N$ for the list of their $q+1$ words
$X_N$. All the following local entropies are on this extended law.
By conditional independence and the preceding information bounds,
\[
   \II(C_N;p,z)\le(q+1)\II(X_N;p,z)=o(N).
\]
For each $0\le j\le q$ we have
\begin{equation}\label{sat}
  \HH([U_j]_l\mid C_N)=Ne+o(N),\qquad
  \II(([U_j]_l,C_N);V)=o(N).
\end{equation}
For $j=0$ the upper bound follows from \eqref{upper} by subtracting
the word entropy. Given $V,[U]_l,X_N$ the inverse formula for $w$
leaves diameter $O(2^{-l}+e^{-S_N})$, hence residual entropy
$o(N)$ for $[w]_l$. Therefore
\[
 \HH([U]_l\mid C_N,V)\ge
 \HH([w]_l\mid p,V)-\II(C_N;p,z)-o(N)\ge Ne-o(N).
\]
This proves both assertions for $j=0$, since $\II(C_N;V)=o(N)$.
Exchange the futures for all other indices. In particular no
injectivity of the coding of $x$ is required.

For the differential calculation let $b$ be a variation of $V$
at fixed $U$. In the row basis $(P_0;L)$ write
\[
  \dot P_0=A P_0+vL,\qquad \dot L=C L ,
 \qquad v=b_P N(P_0)(L N(P_0))^{-1}.
\]
Define the isomorphism $\mathcal T:E\to E$ taking $w$ to the
variation of the row space coordinate of $L$ under $L\mapsto L+wP_0$.
Here $A,v,C,\mathcal T$ refer to the current lift and variation,
independently of the shear parameter $r$.

Modulo rows of $L+rP_0$, the variation of this translated bottom
block is
$(rA-Cr-rvr)P_0$. Holding $V$ fixed, variations of $L$ are exactly
$wP_0$, also before translation. Hence
\begin{equation}\label{jet}
 \mathcal L(U,V,r)b:=(D_UF)^{-1} D_VF\,b
            =\mathcal T(rA-Cr-rvr).
\end{equation}
For every $v\ne0$, the matrices $rvr$ span $E$ as $r$ varies.
Indeed for $r=ab^t$ they are $(b^tva)ab^t$, and pairs giving
nonzero scalar are dense. Thus the determinant with columns
$\mathcal L(U,V,r_j)b$, $1\le j\le q$, is a nonzero polynomial
in the $q$ independent matrix arguments whenever $b_P N(P_0)\ne0$.
Its part of degree two in each argument already suffices.
Conditionally on the original sample, the extra futures have
independent laws giving no mass to any proper algebraic set, also
after restriction. Iterated conditioning gives the same property
for their tuple. This property passes to the law of
$(r_1,\ldots,r_q)$ given $(U,V)$, since it is a mixture of such
translated product kernels. In particular the determinant vanishes
with conditional probability zero for any such fixed $b$.

\section{Comparing at a random scale}\label{compare}
Choose $i$ uniformly from $0,\ldots,l-1$, independently.
Put $a=2^{-i}$, and write
\[
  \ell=(i,C_N,[V]_i),\quad Z=2^i(V-V_i),\quad
  \sigma=\law(Z\mid\ell),\quad m_j=\law(U_j\mid\ell).
\]
Here $m_j$ are local distributions, distinct from Haar probability.
Let $d_i$ be the supremum of integral differences over tests of
absolute value at most one with Lipschitz constant at most $2^i$.
For each fixed $k\ge1$ and $A_j=([U_j]_l,C_N)$,
\[
  \frac1l\sum_{b=0}^{l-1}
  \II(A_j;[V]_{b+k}\mid [V]_b)
       \le\frac{k}{l}\II(A_j;V)=o(1)
\]
by telescoping nested boxes.

By the chain rule and Pinsker's inequality,
\[
 \EE\|\law([U_j]_l\mid\ell,[Z]_k)
       -\law([U_j]_l\mid\ell)\|_{\rm TV}=o(1).
\]
Using just $C_N$ in the same bound gives mean total variation
$o(1)$ between the level-$k$ discretizations of $\sigma$ and
$\sigma_i$ from Lemma~\ref{tangent}. Sending $k$ to infinity
after $N$ shows that their mean bounded Lipschitz distance tends
to zero.

Take $\ell$-measurable approximations $\hat r_j$ using the words
in $C_N$ and admissible representatives of their $x$ values.
The first source hypothesis and ergodicity give
\[
  \EE\min(1,2^i|r_j-\hat r_j|)\longrightarrow0.
\]
Indeed each sampled $S_N/N$ tends to $\bar s$ in probability, so
the assertion holds uniformly below $(1-\epsilon)l$, then let
$\epsilon$ decrease. Thus variable step lengths cause no rate
assumption. Discard a fixed number of initial scales where rounded
boxes might leave the enlarged chart. They have negligible weight.

Given $\ell$ draw $Z_1,Z_2$ independently from $\sigma$. For
each $j\ge1$, set $F_b(u)=F(u,V_i+aZ_b,\hat r_j)$, $b=1,2$.
We have
\[
          \EE\,d_i((F_b)_*m_0,m_j)=o(1).
\]
To see this, round $Z_b$ to the corner of its level-$k$ box at
cost $O(2^{-k})$. Use the actual law of $U$ conditional on that
subbox and $\ell$ in place of $m_0$, at mean cost $o(1)$ for
fixed $k$ by the total variation bound and rounding $U$ to
level $l$ at cost $O(2^{i-l})$. Restore the actual $Z,r_j$ in
the map with the preceding error bounds. The output is $U_j$
under the finer conditioning. Remove the subbox conditioning
by the same argument for $U_j$, then let $k$ grow. The total
variation bounds are inside the expectations, so the tests may
depend on the labels and subboxes.

Apply $F_2^{-1}$ to compare the two images. The inverses are
uniformly Lipschitz on the needed sets by the enlarged charts,
and Lipschitz tests can be extended with the same bounds.
Taylor expansion gives uniformly
\[
   F_2^{-1}F_1(u)=u+aL_j(u)+O(a^2),\qquad
   L_j(u)=\mathcal L(u,V_i,\hat r_j)(Z_1-Z_2).
\]
Hence, for all $1\le j\le q$ using the \emph{same} pair,
\begin{equation}\label{invariance}
 \EE\,d_i(m_0,(\id+aL_j)_*m_0)=o(1).
\end{equation}
The fields are uniformly bounded and Lipschitz on the working
box. We may extend them by clamping the argument to that box.

\section{Obtaining a small basis}\label{basis}
For $u$ drawn independently of the pair from $m_0$ given $\ell$,
we claim
\begin{equation}\label{basisprob}
 \lim_{\rho\downarrow0}\limsup_{N\to\infty}
 \Pr\{|\det(L_1(u),\ldots,L_q(u))|\le\rho\}=0 .
\end{equation}
Use a Lipschitz majorant of the event supported on determinant
of absolute value below $2\rho$. For fixed $\rho$ replace the
pair law by $\sigma_i\otimes\sigma_i$ using the mean bounded
Lipschitz estimate. The error tends to zero by uniform smoothness.
The replacement kernel now depends only on $i,V_i$, so we may use
the actual $U$ for $u$ and replace $V_i,\hat r_j$ by $V,r_j$ in
the fields with vanishing mean error.

In this experiment $b=Z_1-Z_2$ has
$|b_P N(P_0)|\ge\eta$ except with probability whose upper limit
tends to zero with $\eta$, by Lemma~\ref{tangent} and
$N(P_i^0)=N(P_0)+O(a)$. Given $U,V$, the fresh pair and scale
give no information on the $r_j$. For fixed $\eta$ the determinant
small-ball probability tends to zero uniformly over the compact
set of bounded $b$ with $|b_P N(P_0)|\ge\eta$.

Indeed otherwise take a converging subsequence of witnessing
variations. The determinants converge uniformly on the bounded
parameter set, contradicting the polynomial assertion after
\eqref{jet}. The conditional suprema can equivalently be bounded
using countably many rational variations, relaxing the lower
bound to $\eta/2$ and using an open determinant condition.
Bounded convergence followed by $\eta\downarrow0$ proves
\eqref{basisprob}.

Fix $t\in E$ and $0<\delta<1$. Divide the zoom cube into $M$
pieces so small that two draws in one piece give
$|L_j(u)|\le\delta/(2q)$ for all $j$. Their probability of
sharing a piece is at least $1/M$ for every $\ell$. By
\eqref{basisprob} and Markov's inequality, for any $\epsilon>0$
we can fix $\rho>0$ such that, for large $N$, outside an
$(\ell,u)$-set of mass at most $\epsilon$, the conditional
probability of a shared piece and determinant at least $\rho$
in absolute value is at least $c=1/(2M)$. On this event expand
$t$ in that basis and round its coefficients to integers. Thus
for some $b$ in a fixed finite set $\mathcal I\subset\Z^q$,
\[
       |L_b(u)-t|\le\delta/2,\qquad
       L_b(u)=\sum_{j=1}^q b_j L_j(u).
\]
Here the finite bound on coefficients follows from the determinant
lower bound and bounded fields.

Let $\chi$ be a Lipschitz cutoff in $[0,1]$ equal to one on the
ball of radius $\delta/2$ and zero outside radius $\delta$.
Writing $\EE_z$ for pair expectation given $\ell$, define
\[
  W_b(u)=\frac{\chi(L_b(u)-t)}
  {\max(c,\ \EE_z\sum_{b'\in\mathcal I}\chi(L_{b'}(u)-t))}.
\]
For the fixed choices these weights are uniformly Lipschitz and
bounded. The averaged sum of weights is at most one everywhere
and equals one on the good $(\ell,u)$-set.

\section{Translations and maximal entropy}\label{translations}
For any admissible test $\psi$ in $d_i$ we have
\begin{align*}
 &\left|\int W_b(u)\{\psi(u+aL_b(u))-\psi(u)\}\,dm_0(u)\right|\\
 &\hspace{15mm}\le C\left(a+\sum_{j=1}^q
        d_i(m_0,(\id+aL_j)_*m_0)\right).
\end{align*}
To see this telescope along a word of signed unit coefficient
steps to $b$. For a positive step from coefficient vector $b'$,
test against $W_b(u)\psi(u+a L_{b'}(u))$. This has bounded
supremum and Lipschitz constant $O(a^{-1})$. Replacing $u$ by
$u+aL_j(u)$ changes the weight by $O(a)$ and gives the desired
next argument up to $O(a^2)$. A negative step uses the positive
step in reverse from the smaller coefficient. Word lengths and
constants are fixed before $N$ tends to infinity.

Apply \eqref{invariance}, average the last estimate over the
pair and sum over $\mathcal I$. On the support of $W_b$, changing
the displacement to $t$ in rescaled units costs at most $\delta$
in the test. The omitted weight costs at most twice the conditional
mass of the bad set. The bounds hold uniformly in the test, so
with $\tau_v$ denoting translation by $v$,
\[
 \limsup_N\EE\,d_i(m_0,(\tau_{at})_*m_0)
       \le \delta+2\epsilon .
\]
This proves convergence to zero for every fixed translation.

For fixed $B_0>2$ convolve $m_0$ with uniform measure on
$[0,aB_0]^q$. The resulting law has mean $d_i$ distance $o(1)$
from $m_0$ by integration. In units of $a$ the smoothed law has
mass $O_q(\eta)$ within $\eta$ of the grid hyperplanes
with a coordinate in $\frac12\Z$, by counting hyperplanes in each enlarged cube.
Majorizing a union of level $i+1$ boxes by a cutoff decreasing to zero
within $a\eta$ of its closure, and likewise for the complement,
gives mean total variation $o(1)$ for the level $i+1$ box laws,
by taking $N\to\infty$ then $\eta\downarrow0$.

Each uniform cube gives uniform next digits in complete unit
parent cells, losing at most $2q/B_0$ of its mass at the ends.
Concavity gives conditional next-digit entropy at least
$(1-2q/B_0)q\log2$ for the smoothed law. Changing a joint law
by total variation $\epsilon$ changes that entropy by at most
$H_2(\epsilon)+\epsilon q\log2$, by decomposing into a common
part and two remainders. Averaging over labels and scales gives
\begin{align*}
 \HH([U]_l\mid C_N)&\ge
 \sum_{i=0}^{l-1}\HH([U]_{i+1}\mid [U]_i,C_N,[V]_i)\\
 &\ge l(1-2q/B_0)q\log2-o(l).
\end{align*}
Send $B_0$ to infinity. Boundedness gives the opposite bound
$l q\log2+O(1)$. By \eqref{sat} this proves
\begin{equation}\label{full}
                   h_J=h+q\bar s .
\end{equation}

\section{Decoding and independence}\label{localend}
We supply the entropy upper bound needed to interpret equality:
\begin{equation}\label{code}
       h_J\le\HH_P(\omega_1\mid p,g)+q\bar s .
\end{equation}
Fix $\epsilon>0$ and choose a compact starting set of mass
$>1-\eta$. Use one exceptional codeword for starts outside it
or when $S_N>N(\bar s+\epsilon)$. Its probability is at most
$\eta+o(1)$. Cover the compact set by finitely many charts
$g=b u(v)g_*$ with $b$ block upper triangular, $v\in E$.
For desired accuracy $\delta$, round $b$ at sufficiently small
fixed mesh and $v$ at mesh $c_\delta e^{-N(\bar s+\epsilon)}$.
The resulting code $D_N$ has
\[
        \HH(D_N)\le qN(\bar s+\epsilon)+O_{\eta,\delta}(1).
\]
Given this code and the first $j$ source letters one can reconstruct
$g_j$ within $\delta$ for $0\le j\le N$ on good codes. In fact
the initial relative motion is $\hat b u(\hat v-v)b^{-1}$.
Forward conjugation is uniformly bounded on the compact upper
block factors and expands the shear by at most $e^{S_N}$.

Predict the next source symbol using a fixed finite past and the
reconstructed state. More precisely choose a probability vector
depending on that finite past and continuously on the lattice,
constant in the lattice off a compact set for each past, with entries
bounded below by a positive constant, whose expected log loss
on the true data is at most $\HH_P(\omega_1\mid p,g)+\epsilon$.
Condition first on longer finite pasts and $g$, mix in a little
uniform measure, then approximate in $L^1$ by continuous simplex
vectors using regularity. The floor on probabilities makes log
loss uniformly continuous on these choices.

The conditional entropy chain rule given $D_N$ bounds the symbol
cost by this predictor's log loss using the known prefix and the
approximate lattice. This holds even though the code can depend
on the future. A fixed initial prefix costs $O(1)$. The extra rate
is arbitrarily small for small $\delta,\eta$ by uniform continuity
and bounded loss on exceptional codes. Given the code and the
whole symbol block, restoring the return symbols has arbitrarily
small rate by precisely the finite coarsening and compact core
argument of \eqref{predict}, now under $P$ with a fixed accuracy
and the exceptional code. The partition may depend on the whole
source, since away from a fixed number of endpoints the known
block gives arbitrary fixed accuracy in its product metric.
Choose the coarsening and predictor first, then $\eta,\delta$,
then take $N\to\infty$ and finally $\epsilon\to0$. This gives
\eqref{code}.

From \eqref{full} and \eqref{code},
$\HH_P(\omega_1\mid p,g)=\HH_P(\omega_1\mid p)=h$.
Thus the conditional next-symbol laws coincide. Iterate this
identity using invertibility of each $A_i$ once the intervening
letters are known. The whole future is independent of $g$
given $p$. It is also independent of $z$ given $p$ by
\eqref{inn}. Therefore, given $p$, the law $\nu_p$ of $g$ is
the translate by $u(x)$ of a fixed probability for conditional
almost every $x$. Their differences generate a dense subgroup
of $E$. Otherwise a nonzero linear functional integer-valued on
the closed subgroup places those $x$ in countably many parallel
hyperplanes. This proves $u(E)$-invariance of $\nu_p$.

For every fixed $u(E)$-invariant probability $\zeta$ on $X_d$,
$(a_t)_*\zeta\to\Ha$ as $t\to\infty$. Indeed first average $\zeta$
over a smooth small neighborhood in $u(E)$, leaving it unchanged,
then on the left over a smooth small neighborhood in the opposite
block parabolic. The product map is a local diffeomorphism,
giving an absolutely continuous law. Its translates converge to
Haar by mixing \cite{HM} and $L^1$ approximation. The extra
parabolic motions remain uniformly small after conjugation by
all $a_t$, $t\ge0$. Use compactly supported continuous tests and
shrink the neighborhoods. Further block rotations, even varying
with time, preserve convergence by compactness.

Writing $p_N$ for the source past at time $N$, conditional
independence now gives
\[
   \nu_{p_N}=(A_{\omega_N}\cdots A_{\omega_1})_*\nu_p
\]
along almost every trajectory simultaneously for all $N$. The
past at $N$ knows the original past and intervening symbols.
The right side tends to Haar since $S_N\to\infty$. The left side
has the same distribution for every $N$, so $\nu_p=\Ha$ almost
surely. This proves Proposition~\ref{interior}.\hfill$\square$

\section{The similarity process}\label{apps}
We verify the nonconcentration required in Section~\ref{coupling}.
For $\theta_p=\law(x\mid p)$ on the fixed compact attractor,
\eqref{span} implies there exist $\delta,\epsilon>0$ and a set
of pasts of positive probability on which
\[
   \sup_H \theta_p\{y:\dist(y,H)<\delta\}\le1-\epsilon ,
\]
where $H$ ranges over affine hyperplanes. Indeed use compactness
of the relevant unit normals and offsets and then countable
choices of the constants. Almost every path returns to these
pasts infinitely often by ergodicity.

Fix a typical initial past. The return assertion holds for almost
every conditional continuation. If $\theta_p$ charges a polynomial
zero set, choose such a nonzero polynomial of least degree. At
almost every point of the positive-mass part its gradient is nonzero,
since a nonzero partial derivative has smaller degree. Given the
first $N$ letters, the conditional mass of this zero set tends
to one along almost every such continuation by martingale
convergence. But the law is the image of $\theta_{p_N}$ by a
similarity of ratio $e^{-S_N}$. Pulling the zero set back inside
the bounded attractor puts it within $O(e^{-S_N})$ of a hyperplane,
by Taylor expansion at the realized regular point. This contradicts
the returns. The polynomial may be chosen after fixing $p$ since
this martingale argument takes place in its conditional space.
The diameter hypothesis follows from contraction.

Let $z_j=g_{\omega_j}\cdots g_{\omega_1}z_0$ and
$y_j=u(x(T^j\omega))z_j$. The recursion gives $y_{j+1}=A_{\omega_{j+1}}y_j$.
Take any weak limit of the empirical pairs $(T^j\omega,y_j)$
on $\Omega\times\bar X$. The law is invariant and projects to
$\PP$ almost surely. For any future cylinder function $f$,
past cylinder function $b$ and continuous $\psi$ on $\bar X$, the
averages of
\[
   (f-\EE(f\mid p))(T^j\omega)\, b(T^j\omega)\,\psi(z_j)
\]
tend to zero almost surely. The weight is measurable through $j$,
and splitting indices into residues modulo a length exceeding
the future range gives bounded martingale differences in each.
Use a countable determining family of tests. Replace the measurable
conditional mean by continuous cylinder approximations in $L^1$
using Birkhoff also for their absolute errors. The map $x$ is
continuous, so the resulting identity passes to all weak limits,
giving \eqref{inn}.

The mean increment of Section~\ref{escape} is nonnegative in every
limit, by telescoping the nonnegative lattice height from fixed
$y_0$. Lemma~\ref{boundary} and Proposition~\ref{interior} give
$\PP\otimes\Ha$. Replacing $y_j$ by $z_j$ preserves this limit
by continuity and Haar invariance.

Averaging additionally over $0\le u<s_i$ and $k\in\cK$, with
normalization by $\bar s$, shows that compact rotation averages
of the continuous empirical laws of $a_t y_0$ tend to Haar.
Indeed the $j$th time interval begins at $S_j$ and its initial
point differs from $y_j$ by a block rotation, absorbed by the
average. The roof depends only on one symbol, $S_N/N\to\bar s$
and the final partial interval is negligible. Any weak limit on
$\bar X$ of the continuous laws is $a_t$-invariant. Its rotation
translates are too and their mean is Haar. Since Haar is ergodic
by \cite{HM}, extremality gives Haar almost everywhere in this
decomposition, hence also for the original limit. This proves
Theorem~\ref{walk}.\hfill$\square$

\section{Two ends of a hyperbolic toral orbit}\label{toral}
We now prove Theorem~\ref{tor}. Replace $\gamma$ by $\gamma^2$
and work on each ergodic component. There are at most two,
interchanged in the two-component case, and each has positive
entropy by the power formula and conjugacy. Indeed the fixed
space of the squared Koopman operator consists of the $1,-1$
eigenspaces, each of dimension at most one. Odd translates can
be handled by applying the result also to $v\gamma$.

Choose $h_0>0$ and $G\in\SL_2(\R)$ with
\[
  \diag(e^{-h_0},e^{h_0})G=G\gamma^{-2},\qquad
  F=\diag(e^{-h_0},e^{h_0},1).
\]
On the compact torus of lattices
\[
   M(v)=\diag(G,1)L_v=u(w)\diag(G,1)\Z^3,\quad
   w=-vG^{-1}\pmod{\Z^2 G^{-1}},
\]
$F$ implements $v\mapsto v\gamma^2$. The period lattice in the
formula for $w$ is preserved by the action
$w\mapsto(e^{h_0}w_1,e^{-h_0}w_2)$. Denote the ergodic law on
this torus by $\lambda_0$. Use $B=a_{h_0}=D_{2h_0/3}$.

Take a finite partition into sufficiently small cells admitting
bounded lifts of $w$ with small diameter. For points with equal
symbols at two consecutive times, their within-cell difference
propagates by the displayed linear map without a period correction.
Indeed the sum of the two relevant diameter bounds is less than
the shortest nonzero period, also for the inverse map. Thus the
two-sided partition generates. Denote the corresponding names
read in the $F$ and $F^{-1}$ directions by $\omega^+,\omega^-$
respectively and their laws by $\PP_+,\PP_-$. We always use the
same partition in both orientations.

Let $x_+$ be the first lifted coordinate of the current cell,
$x_-$ the second, each on its oriented name. Agreement through
times $0,\ldots,N$ in that orientation bounds its variation by
$C e^{-Nh_0}$. These coordinates therefore have continuous versions
on the compact symbolic supports by uniform extension. On a
common past the other coordinate agrees exactly. The conditional
law of the relevant $x_\pm$ given its past is nonatomic. The
conditional probability of the realized next $N$ symbols is a
product of successive one-step probabilities, whose negative log
divided by $N$ tends to the positive entropy by Birkhoff. The
conditional name has no atoms and is determined by the past
and the varying coordinate.

For $M$ with law $\lambda_0$, fix $C<\infty$ and at horizon $N$
allow any integer $j$ with $|j|\le CN$. Record for $0\le k<N$
\[
  \omega_k^+=\omega^+(F^{j+k}M),\qquad
  \omega_k^-=\omega^-(F^{j-k}M),\qquad
  y_k=B^k F^j M .
\]
Here each $\omega_k^\pm$ is a full name. The two sources advance
by one shift while the target advances by $B$. On a common conull
set for all integer $C$, every subsequential empirical limit for
arbitrary choices of $j$ is invariant and its two individual
source marginals are $\PP_\pm$. For any fixed bounded measurable
source test imposed beforehand, two-sided Birkhoff gives the
required uniformity by differences of partial sums with endpoints
bounded by $(C+1)N$. The joint source law is not specified in advance.

\section{Conditional resampling on one ray}\label{endsec}
Write $u_+(r)=u((r,0))$, $u_-(r)=u((0,r))$. For the positive
end, the partially corrected lattice
\[
          z_{+,k}=u_+(-x_+(\omega_k^+))\,y_k
\]
is measurable with respect to the original symbols through $j+k$.
Indeed $y_k=B^k F^{-k}(F^{j+k}M)$ and $B^k F^{-k}$ centralizes
$u_+$. On a common past the only possible difference at $j+k$
is the shear by the difference in $x_+$. This proves the assertion
by disintegration. The negative orientation has the same property
using $B^k F^k$, which centralizes $u_-$.

For a future cylinder test $f$ of range $r$ at the positive end,
multiply its centered value
\[
          (f-\EE_{\PP_+}(f\mid p_+))(\omega_k^+)
\]
by a past cylinder at that end, an arbitrary fixed finite cylinder
at the negative end, and a continuous test of $z_{+,k}$. The
negative cylinder sees indices at most $j-k+O(1)$ in the original
name. For all sufficiently large $k$ the weight is thus measurable
through $j+k$, and the product has conditional mean zero there.
It is measurable through $j+k+r$. In each residue class modulo
$r+1$ these are bounded martingale differences for fixed $j$.
Azuma's inequality bounds the probability that the absolute
average exceeds any fixed $\epsilon>0$ by $O(e^{-c_\epsilon N})$
for large $N$, uniformly in $j$. Sum over $|j|\le CN$ and over
$N$. The same reasoning applies to the other end in reverse
time.

Use countably many determining tests and approximate the measurable
conditional means by cylinders in $L^1$, imposing the uniform
Birkhoff property also for their errors. Thus under every joint
limit the conditional law of each whole oriented name given its
past, the entire other name and its own corrected lattice is its
original law given its past. This step uses separated fixed
blocks before taking limits. It never conditions a finite-time
martingale on the entire opposite infinite name.

Let $x=(x_+,x_-)$ and $z=u(-x)y$ in the limit. The two shears
commute, so after conditioning on the opposite name one can
replace each partial correction by $z$. Iterated conditioning
now gives
\[
 \law(\omega^+,\omega^-\mid p_+,p_-,z)=
  \PP_+(\cdot\mid p_+)\otimes\PP_-(\cdot\mid p_-).
\]
For example integrate a product of future tests by first replacing
the positive test by its past mean, then the negative test by its
past mean. Forgetting $z$ gives the same formula. This proves
\eqref{inn} for the joint source. The product of two nonatomic
scalar laws gives zero mass to any nonzero polynomial zero set
by successive one-variable conditioning. The diameter hypothesis
was checked above with constant step $h_0$. The source law may
have different ergodic components, covered by the reduction in
Section~\ref{coupling}.

The initial lattices $F^j M$ remain on the same compact torus, so
the nonnegative terminal height gives a nonnegative limiting
mean increment uniformly over these choices. Lemma~\ref{boundary}
and Proposition~\ref{interior} identify every target limit as Haar.
Compactness of the space of probabilities on $\bar X$ makes the
convergence uniform, since a failing sequence would have such a
limit.

Fill the intervals between grid times by bounded diagonal
translations and remove the fixed factor $\diag(G,1)$, which
commutes with $D_s$. This gives the continuous assertion with
the same allowed linear range after adjusting the constant. For
any other fixed step every limit of sampled probabilities is
invariant under that step, and averaging over one step gives
the continuous limit. Haar is ergodic under the step by
\cite{HM}, hence extremality gives Haar for the sampled limit.
This argument works deterministically for every fixed step on
the same conull set. Applying the square reduction including the
odd translates proves Theorem~\ref{tor}.\hfill$\square$

\section*{Consequences and limits}
For $\lambda$ as in Theorem~\ref{tor}, almost every individual
orbit visits every nonempty open set at arbitrarily large times
with at least its Haar mass as lower time density. For sets whose
boundary has Haar measure zero the density equals the Haar mass.
This applies in particular at $j=0$, with no auxiliary averaging.
The no-escape hypothesis of Einsiedler, Fishman and Shapira
\cite[Theorem 1.8]{EFS} follows also for their dual convention
by inverse transpose and a fixed sign change. The positive
dimension condition follows from positive entropy in this setting
\cite[Remark 1.4]{EFS}. Consequently both of their shifted
Littlewood conclusions hold for these laws almost everywhere,
simultaneously for all shifts. The statement allows exceptional
individual slopes.

For $n=m=1$, base-$b$ digits with $s_i=\log b$, $k_i=1$ and
$c_i=i/b$ give $x$ equal to the ordinary base-$b$ expansion.
An ergodic invariant law of multiplication by $b$ with positive
entropy has nonatomic conditional futures by the same information
argument used on the torus. Thus \eqref{span} holds. The
geodesic genericity conclusion specializes to this case, and
implies continued fraction normality by \cite[Theorem 13.1]{SW}
with the usual change to the upper shear convention.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.


\begin{thebibliography}{9}
\bibitem{EFS} M. Einsiedler, L. Fishman and U. Shapira.
\emph{Diophantine approximations on fractals}. \arx{0908.2350}.
\bibitem{HM} R. Howe and C. Moore. \emph{Asymptotic properties of
unitary representations}. J. Funct. Anal. 32 (1979), 72--96.
\bibitem{PS} R. Prohaska and C. Sert.
\emph{Markov random walks on homogeneous spaces and Diophantine
approximation on fractals}. \arx{1907.08090}.
\bibitem{Shi} R. Shi. \emph{Convergence of measures under diagonal
actions on homogeneous spaces}. \arx{1103.1244}, version 5.
\bibitem{SW} D. Simmons and B. Weiss.
\emph{Random walks on homogeneous spaces and Diophantine approximation
on fractals}. \arx{1611.05899}.
\end{thebibliography}
\end{document}